\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Oscillation stability of unary formulas in stable Banach structures}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\osK}{\mathbb{K}}
\newcommand{\osN}{\mathbb{N}}
\newcommand{\osR}{\mathbb{R}}
\newcommand{\osC}{\mathbb{C}}
\newcommand{\osU}{\mathcal{U}}
\newcommand{\osV}{\mathcal{V}}
\newcommand{\osW}{\mathcal{W}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\osc}{\operatorname{osc}}
\newcommand{\osba}{\mathbf{a}}
\newcommand{\osbbv}{\mathbf{b}}
\newcommand{\osbd}{\mathbf{d}}
\newcommand{\osbh}{\mathbf{h}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\title[Oscillation stability in Banach structures]{Oscillation stability of unary formulas\\ in stable Banach structures}
\date{}
\subjclass[2020]{Primary 03C45. Secondary 46B20, 46B45}
\keywords{Banach spaces, continuous logic, oscillation stability, stable functions, convolution of types}
\begin{document}
\begin{abstract}
Let $X$ be a real or complex Banach structure with stable continuous
theory. We prove that every unary formula on the ball, with parameters,
has arbitrarily small oscillation on the unit sphere of a further
closed infinite-dimensional subspace of each closed infinite-dimensional
subspace of $X$. This answers a question of Hanson. The analytic step
is a block selection theorem for uniformly continuous functions on
$\ell_p$, $1\le p<\infty$, whose translates satisfy a double-limit
condition. Harmonic weights give approximate fixed points on dense
sets of translation types. A Baire category argument then yields an
exact fixed point without assuming joint continuity.
\end{abstract}
\maketitle

\section{Introduction}

Write $B_X$ and $S_X$ for the closed unit ball and the unit sphere of
a Banach space $X$ over $\osK=\osR$ or $\osC$. For a real-valued function $f$
on a set $A$ put
\[
 \osc_A f=\sup_{x,y\in A}|f(x)-f(y)|.
\]
A function on $S_X$ is \emph{oscillation stable} if, for every
infinite-dimensional closed subspace $Y$ of $X$ and every $\varepsilon>0$,
there is an infinite-dimensional closed subspace $Z$ of $Y$ with
$\osc_{S_Z} f<\varepsilon$. All linear subspaces are taken over the
given scalar field. We discuss nonclosed subspaces after the proof
of Theorem~\ref{main}.

The subspace $Z$ may depend on the function, on $Y$ and on
$\varepsilon$. The estimate must hold simultaneously for all pairs of
unit vectors in $Z$.

Hanson \cite[Question 4.3]{H} (see also \cite[Question 6.21]{HM}) asked whether stability of the theory of
a Banach structure implies oscillation stability of its unary formulas.
The issue is to control the sphere of an infinite-dimensional subspace
inside the given model. Finding an indiscernible subspace in an
elementary extension does not by itself supply such control.

\begin{theorem}\label{main}
Let $X$ be a Banach structure with stable continuous theory. For every
unary formula $\varphi$ on the ball sort, with parameters allowed from
the structure, the restriction of $\varphi$ to $S_X$ is oscillation stable.
\end{theorem}

We use Hanson's language \cite[Section~1.1]{H}. The distinguished sort is
$B_X$ with its norm metric. For every finite scalar tuple $\osba$ the
language gives the norm of $v=\sum_i a_i x_i$ and the ball-valued
operation $\sigma_{\osba}(\bar x)=v/\max\{1,\norm{v}\}$. Other sorts
and symbols are allowed. We use the usual bounded metric conventions
of continuous logic, with distances available on each sort and fixed
continuity moduli for the symbols. Bounded predicates may be rescaled
to $[0,1]$.

We use stability in the sense of absence of the order property
\cite[Definitions 7.1 and 8.2]{BYU}. Thus for each formula $\psi(u,v)$
and each $\eta>0$, no model of the theory contains sequences
$(u_i),(v_i)$ such that
\[
 |\psi(u_i,v_j)-\psi(u_j,v_i)|\ge\eta\qquad(i<j).
\]
Only this exclusion in the given structure will be needed.
Section~\ref{application} explains how it gives the analytic
hypothesis below.

Let $E$ be a Banach space. We say that $F:E\to[0,1]$ has the
\emph{double-limit property for sums} if
\begin{equation}\label{dl}
 \lim_{i\to\osU}\lim_{j\to\osV}F(x_i+y_j)
 =
 \lim_{j\to\osV}\lim_{i\to\osU}F(x_i+y_j)
\end{equation}
for all bounded sequences $(x_i),(y_j)$ in $E$ and all free ultrafilters
$\osU,\osV$ on $\osN$. The next theorem is the analytic core of the proof.
A block sequence consists of nonzero finitely supported vectors with
successive, disjoint supports in the standard basis. Square brackets
around a sequence denote its closed linear span.

\begin{theorem}\label{analytic}
Let $1\le p<\infty$ and $E=\ell_p(\osN;\osK)$. Suppose that
$F:E\to[0,1]$ is uniformly continuous and satisfies \eqref{dl}.
For every $\varepsilon>0$ there is a normalized block sequence $(u_j)$
in $E$ such that
\[
 \osc_{S_{[u_j]}} F<\varepsilon .
\]
\end{theorem}

To see how Theorem~\ref{analytic} enters the proof of
Theorem~\ref{main}, fix a subspace $Y$ as in the definition of
oscillation stability. The Krivine--Maurey theorem \cite{KM} gives
an isomorphic embedding of some $\ell_p$ into $Y$ once we know
that the norm is stable. Rescale the embedding $J$ so that
$\norm{Jx}\ge\norm{x}_p$. We apply Theorem~\ref{analytic} to
\[
 F(x)=\varphi\bigl(Jx/\max\{1,\norm{Jx}\}\bigr).
\]
For unit $x$, this evaluates $\varphi$ in the direction of $Jx$.
The image of the resulting block subspace gives the required $Z$.

The advantage of working on $\ell_p$ is that the distance between two
linear combinations of the same normalized blocks is exactly the
$\ell_p$ distance between their coefficient vectors. This lets us
study translates of $F$ without assuming convexity or homogeneity.

The use of minimal families and continuity points of convolution maps
comes from the theory of stable Banach spaces. See Krivine and
Maurey~\cite{KM}, Raynaud~\cite{R}, and the discussion preceding
Lemma~5.5 in the preprint version of Braga and Swift~\cite{BS}. The key estimate here is that
subdividing the harmonic weights into a fixed number of proportions
changes the coefficient vector very little up to permutation. This
estimate survives tensoring with any normalized coefficient vector.
It therefore holds on a dense set in a minimal family, so we can
pass to the limit at a point of continuity of the diagonal map.

\paragraph{Formalisation.}
Theorems~\ref{main} and~\ref{analytic} have been formalised in Lean~4
\cite{Lean} using mathlib \cite{Mathlib}. We describe the scope of
the formalisation at the end of the paper.

\section{Translation types and normalized convolution}\label{types}

Throughout Sections~\ref{types}--\ref{blocks} fix $p,E,F$ as in
Theorem~\ref{analytic}. Set
\[
 \omega(s)=\sup\{|F(x)-F(y)|:\norm{x-y}_p\le s\},\qquad s\ge0.
\]
Thus $\omega(s)\to0$ as $s\downarrow0$. For a finitely supported unit
vector $u$ define its translation profile by
\[
 q_u(x,t)=F(x+tu),\qquad (x,t)\in E\times\osK .
\]
We use the following space of \emph{translation types}.
\[
 K=\bigcap_{m\ge1}
 \overline{\{q_u:u\in S_E\cap c_{00},\ \min\supp u>m\}},
\]
where $c_{00}$ denotes the finitely supported vectors and the closures
are in the product $[0,1]^{E\times\osK}$. These types record only values
of translates of $F$.

\begin{lemma}\label{rep}
The space $K$ is nonempty, compact and metrizable. Each $q\in K$
satisfies $q(x,0)=F(x)$ and
\begin{equation}\label{mod}
 |q(x,t)-q(y,s)|\le\omega(\norm{x-y}_p+|t-s|).
\end{equation}
There is a normalized block sequence $(u_n)$ for which $q_{u_n}\to q$
pointwise, uniformly on each compact subset of $E\times\osK$.
\end{lemma}
\begin{proof}
The defining closed sets are nested and nonempty in a compact product.
Each profile satisfies the stated identities and inequalities, which
pass to the closures. Restriction to a countable dense subset of
$E\times\osK$ is continuous and injective on $K$, hence an embedding
by compactness. Enumerate this dense subset. Choose $u_n$ with support
beyond all earlier supports and with profile within $1/n$ of $q$
on the first $n$ points. The common modulus gives pointwise convergence
everywhere and uniform convergence on compact sets by finite nets.
\end{proof}

We also use representatives on countably infinite index sets $I$ with
a free ultrafilter $\osU$. A family $(u_i)_{i\in I}$ of finitely supported
unit vectors represents $q$ if $\min\supp u_i\to_{\osU}\infty$ and
$q_{u_i}\to_{\osU} q$ pointwise. Every such limit lies in $K$. Conversely,
the sequence in Lemma~\ref{rep} represents $q$ along any free
ultrafilter on $\osN$. For countable index sets the product ultrafilter
$\osU\otimes\osV$ is taken in the order
$\lim_{i\to\osU}\lim_{j\to\osV}$. We may use \eqref{dl} on any two
countably infinite index sets by reindexing.

\begin{lemma}[Permutation of limits]\label{perm}
Let $z^{(j)}_{i_j}$, $1\le j\le k$, be bounded families in $E$ indexed
by countably infinite sets with free ultrafilters $\osU_j$. For fixed
$x\in E$ the value
\[
 \lim_{i_1\to\osU_1}\cdots\lim_{i_k\to\osU_k}
 F\left(x+\sum_{j=1}^k z^{(j)}_{i_j}\right)
\]
is unchanged by any permutation of the limits, with each index
retaining its ultrafilter.
\end{lemma}
\begin{proof}
For $k\ge2$ group the last $k-1$ indices into one product index with
the iterated product ultrafilter. This is a free ultrafilter on a
countably infinite set. The sum of the corresponding families is
bounded. Applying \eqref{dl} to this sum and $x+z^{(1)}_{i_1}$ moves
the first limit to the last position. Also, after fixing all outer
indices, we may interchange the last two limits by absorbing the
fixed translation into one summand in \eqref{dl}. The cyclic rotation
and the transposition of the last two positions generate all
permutations.
\end{proof}

Call a finite coefficient vector $\osba=(a_1,\ldots,a_k)$ normalized
if $\sum_j|a_j|^p=1$. For $q_1,\ldots,q_k\in K$ choose representatives
$(u^{(j)}_{i_j},\osU_j)$ and set
\begin{equation}\label{conv}
 M_{\osba}(q_1,\ldots,q_k)(x,t)=
 \lim_{i_1\to\osU_1}\cdots\lim_{i_k\to\osU_k}
 F\left(x+t\sum_{j=1}^k a_j u^{(j)}_{i_j}\right).
\end{equation}
Write $T_{\osba}q=M_{\osba}(q,\ldots,q)$ and use $M_{a,b}$ for $M_{(a,b)}$.

\begin{proposition}\label{algebra}
Formula \eqref{conv} defines an element of $K$ independently of
representatives. Simultaneous permutation of coefficients and arguments
does not change it, and zero coefficients can be deleted with their
arguments. Substituting normalized convolutions into another normalized
convolution multiplies the coefficients within each group by its outer
coefficient and concatenates the resulting lists. In particular,
\begin{equation}\label{tensor}
 T_{\osba}T_{\osbbv}q=T_{\osba\otimes\osbbv}q,\qquad
 \osba\otimes\osbbv=(a_i b_j)_{i,j}.
\end{equation}
Each $M_{a,b}$ is separately continuous. For normalized $\osba,\osbbv$
of the same length,
\begin{equation}\label{coeff}
 |T_{\osba}q(x,t)-T_{\osbbv}q(x,t)|
 \le \omega\bigl(|t|\norm{\osba-\osbbv}_p\bigr).
\end{equation}
\end{proposition}
\begin{proof}
Lemma~\ref{perm} permits moving any selected index to the innermost
position. Its limit is then the evaluation of $q_j$ at the translated
argument and scalar $ta_j$. Thus changing that representative has
no effect. The same lemma gives permutation invariance, and zero
coefficients contribute nothing.

In the product ultrafilter the supports are successive on a large set.
Indeed, with all preceding indices fixed, the next support begins
beyond their union on a set in the next ultrafilter. The first support
also escapes each fixed initial segment. On the set of successive
supports the vector $\sum_j a_j u^{(j)}_{i_j}$ has norm one.
Replace it elsewhere by a fixed finitely supported unit vector.
This gives a representative on the product index set, proving membership
in $K$. For the substitution rule use a fresh copy of the index set
for each occurrence of a type, even when some types coincide. The
inverse images of the large sets for the inner convolutions have
large intersection in the full product. Thus the exceptional
replacements do not affect the limit. Expanding the product limits
proves the substitution rule, including
\eqref{tensor}. When the same representatives are used for both
coefficient lists, the difference of the two sums has norm exactly
$\norm{\osba-\osbbv}_p$ on the large set of successive supports. This proves
\eqref{coeff}.

For separate continuity let $q_n\to q$ in $K$ and fix $r\in K$.
Choose normalized block representatives $(u_{n,i})_i$ of $q_n$
and $(v_j)_j$ of $r$ along fixed free ultrafilters $\osU,\osV$.
For any free ultrafilter $\osW$ on the $n$-index, \eqref{dl} applied
to the product index $(n,i)$ and the index $j$ gives
\begin{align*}
 \lim_{n\to\osW} M_{a,b}(q_n,r)(x,t)
 &=\lim_{j\to\osV}\lim_{n\to\osW}\lim_{i\to\osU}
       F(x+tbv_j+tau_{n,i})\\
 &=\lim_{j\to\osV}\lim_{n\to\osW}q_n(x+tbv_j,ta)\\
 &=\lim_{j\to\osV}q(x+tbv_j,ta)=M_{a,b}(q,r)(x,t).
\end{align*}
Since every free ultralimit has this value, ordinary convergence
holds at each coordinate. Metrizability gives continuity in the first
variable, and permutation invariance gives it in the second.
\end{proof}

\section{Minimal families and harmonic weights}\label{minimal}

A type $q$ is symmetric if $q(x,\lambda t)=q(x,t)$ for $|\lambda|=1$.
The symmetric types form a closed subset of $K$. They are closed under
normalized convolution, since moving an index to the innermost position
shows that a unimodular factor on its coefficient has no effect when
its type is symmetric.

There is at least one symmetric type. In the real case use
$T_{2^{-1/p}(1,-1)}q$ for any $q\in K$. In the complex case let
$\osba_n$ consist of all $n$th roots of unity times $n^{-1/p}$.
By permutation invariance $T_{\osba_n}q$ is invariant in its scalar
argument under all $n$th roots of unity. Take a convergent subsequence
as $n\to\infty$. Approximating each unimodular scalar by such roots
and using \eqref{mod} proves symmetry of the limit.

By compactness and the chain intersection argument, there exists a
minimal nonempty closed family $C$ of symmetric types closed under
$M_{a,b}$ for $a,b\ge0$, $a^p+b^p=1$. Here and below minimality
is with respect to inclusion. By grouping coefficients into two
normalized lists with outer weights given by their respective norms,
$C$ is closed under all finite nonnegative normalized convolutions.
Zero coefficients may first be discarded.

\begin{lemma}\label{dense}
For each $r\in C$ the set
\[
 D(r)=\{T_{\osbd}r:\osbd\text{ finite, nonnegative and normalized}\}
\]
is dense in $C$.
\end{lemma}
\begin{proof}
The substitution rule gives
$M_{a,b}(T_{\osbd}r,T_{\osbbv}r)=T_{(a\osbd,b\osbbv)}r$,
using concatenation on the right. Thus $D(r)$ is closed under the
specified operations. Keeping the first entry in $D(r)$ and taking
limits in the second shows
$M_{a,b}(D(r),\overline{D(r)})\subseteq\overline{D(r)}$.
Taking limits in the first entry now proves closure of $\overline{D(r)}$
under $M_{a,b}$. Minimality finishes the proof.
\end{proof}

For $p=2$ the harmonic vector and the counting argument below occur
in van Dam and Hayden's work on entanglement transformations
\cite{vDH}. We use the corresponding estimate in $\ell_p$ and track
its behavior under a further tensor product.

Put $H_N=\sum_{j=1}^N j^{-1}$ and
$\osbh_N=((jH_N)^{-1/p})_{j=1}^N$. We identify finite vectors with
their extensions by trailing zeros whenever lengths differ.

\begin{lemma}[Harmonic weights]\label{harmonic}
For every nonnegative normalized vector $\osba$ of length $k$,
\[
 \delta_N(\osba)^p:=
 \min_\pi \norm{\pi(\osba\otimes\osbh_N)-\osbh_N}_p^p
 \le \frac{2(H_{kN}-H_N)}{H_N}
 \le \frac{2\log k}{H_N},
\]
where $\pi$ ranges over permutations of $kN$ positions.
\end{lemma}
\begin{proof}
Arrange the $p$th powers of the entries of $\osba\otimes\osbh_N$ in
decreasing order $w_1\ge\cdots\ge w_{kN}$. For $s>0$,
\[
 \#\{j:w_j\ge s\}\le\sum_{i=1}^k\frac{a_i^p}{sH_N}
 =\frac{1}{sH_N}.
\]
Hence $w_j\le1/(jH_N)$. Let $v_j=1/(jH_N)$ for $j\le N$ and
$v_j=0$ otherwise. Both lists have sum one and $w_j\le v_j$ for
$j\le N$. Since $|s^{1/p}-t^{1/p}|^p\le|s-t|$ for $s,t\ge0$,
\[
 \sum_{j=1}^{kN}|w_j^{1/p}-v_j^{1/p}|^p
 \le\sum_{j=1}^{kN}|w_j-v_j|
 =2\sum_{j>N}w_j\le\frac{2(H_{kN}-H_N)}{H_N}.
\]
The integral bound on the harmonic sum gives the last inequality.
\end{proof}

\begin{proposition}[Uniform estimate on dense sets]\label{estimate}
There are dense subsets $D_N$ of $C$ such that for every $s\in D_N$,
every finite nonnegative normalized $\osba$, and every $(x,t)$,
\begin{equation}\label{uniform}
 |T_{\osba}s(x,t)-s(x,t)|\le\omega\bigl(|t|\delta_N(\osba)\bigr).
\end{equation}
\end{proposition}
\begin{proof}
Fix $q_0\in C$, set $r_N=T_{\osbh_N}q_0$ and take $D_N=D(r_N)$.
Lemma~\ref{dense} applies. For $s=T_{\osbd}r_N$ the two types to
compare are
\[
 T_{\osba\otimes\osbd\otimes\osbh_N}q_0
 \quad\text{and}\quad T_{\osbd\otimes\osbh_N}q_0.
\]
By permutation and zero padding we may use the coefficient vectors
$\osbd\otimes\pi(\osba\otimes\osbh_N)$ and $\osbd\otimes\osbh_N$,
where padding of $\osbh_N$ in the second vector is done before
tensoring. Take $\pi$ minimizing the distance in Lemma~\ref{harmonic}.
The distance between these vectors is
\[
 \norm{\osbd\otimes\bigl(\pi(\osba\otimes\osbh_N)-\osbh_N\bigr)}_p
 =\norm{\osbd}_p\,\delta_N(\osba)=\delta_N(\osba).
\]
Apply \eqref{coeff}. In particular the error is independent of both
the length and the entries of $\osbd$.
\end{proof}

\section{An exact fixed type}\label{fixed}

For any prescribed $s\in C$ we can choose $s_N\in D_N$ with
$d(s_N,s)<1/N$, where $d$ is a compatible metric on $C$.
Thus the estimate \eqref{uniform} is available along a sequence
approaching any continuity point of the diagonal map. A convergent
subsequence of the original types $r_N$ need not have this property.

\begin{lemma}\label{baire}
Let $L$ be a nonempty compact metric space, $G:L\times L\to\osR$
separately continuous, and $h:L\to\osR$ continuous. If
\[
 \{s\in L:|G(s,s)-h(s)|<\eta\}
\]
is dense for every $\eta>0$, then $G(s,s)=h(s)$ on a comeagre
subset of $L$.
\end{lemma}
\begin{proof}
For each $n$ take a finite open cover of mesh below $1/n$ with a
subordinate continuous partition of unity $(\rho_{n,i})_i$. Choose
$c_{n,i}$ in the corresponding open set. The continuous functions
\[
 s\longmapsto\sum_i\rho_{n,i}(s)G(c_{n,i},s)-h(s)
\]
converge pointwise to $g(s)=G(s,s)-h(s)$ by continuity of
$G(\cdot,s)$ at $s$. The Baire category theorem for pointwise
limits of continuous real functions gives a comeagre set of
continuity points of $g$. At each such point $s$, choose $s_n$
within $1/n$ of $s$ with $|g(s_n)|<1/n$. Then $g(s)=0$.
\end{proof}

\begin{theorem}\label{singleton}
Every minimal family $C$ as in Section~\ref{minimal} is a singleton
$\{q\}$. Its unique member satisfies
\begin{equation}\label{fp}
 M_{a,b}(q,q)=q\qquad (a,b\in\osK,\ |a|^p+|b|^p=1).
\end{equation}
\end{theorem}
\begin{proof}
Fix a normalized nonnegative pair $(a,b)$ and a coordinate $(x,t)$.
On $C$ take $G(s,u)=M_{a,b}(s,u)(x,t)$ and $h(s)=s(x,t)$.
Proposition~\ref{algebra} supplies separate continuity. For each
$\eta>0$ the right side of \eqref{uniform} is less than $\eta$ for
all large $N$ by Lemma~\ref{harmonic}. Thus the approximate zero set
in Lemma~\ref{baire} contains $D_N$ for all such $N$.
The desired coordinate identity holds on a comeagre subset of $C$.

Intersect these sets over a countable dense set of normalized
nonnegative pairs and a countable dense subset of $E\times\osK$.
The Baire theorem gives a member $q$ of the intersection. First
extend the identity in $(x,t)$ by \eqref{mod}, then in $(a,b)$ by
\eqref{coeff}. Symmetry allows independent phases on the two
coefficients, proving \eqref{fp}. The singleton $\{q\}$ is closed
under all the required operations, so minimality gives $C=\{q\}$.
\end{proof}

\begin{example}[Failure of diagonal continuity]\label{failure}
On the real Hilbert space $E=(\bigoplus_{j\ge1}\ell_2)_2$ use an
enumeration of the double basis. Set
\[
 P(x)=\sum_j\norm{x_j}_2^4,\qquad F(x)=\min\{1,P(x)\}.
\]
The fourth root of $P$ is a norm bounded by the Hilbert norm, and
$r\mapsto\min\{1,r^4\}$ is Lipschitz on $[0,\infty)$. Thus $F$
is uniformly continuous. To check \eqref{dl}, expand $P(x+y)$.
Besides terms depending on one variable, the mixed terms are scalar
multiples of
\[
 \sum_j\norm{x_j}_2^2\norm{y_j}_2^2,\quad
 \sum_j\langle x_j,y_j\rangle^2,\quad
 \sum_j\norm{x_j}_2^2\langle x_j,y_j\rangle
\]
and their transposes. Each is an inner product of maps bounded on
bounded sets, using respectively the maps
$x\mapsto(\norm{x_j}_2^2)_j$, $x\mapsto(x_j\otimes x_j)_j$ into
the Hilbert sum of Hilbert tensor squares, and
$x\mapsto(\norm{x_j}_2^2x_j)_j$ paired with $y$. Weak ultralimits
in Hilbert balls show that the two orders give the same inner
product. Addition and truncation preserve this equality.

The basis vectors in the $j$th summand give the type
\[
 q_j(x,t)=\min\{1,P(x)+2t^2\norm{x_j}_2^2+t^4\}.
\]
These converge to $q_\infty(x,t)=\min\{1,P(x)+t^4\}$, represented
by a sequence of basis vectors from distinct summands. For
$T=T_{(2^{-1/2},2^{-1/2})}$, the normalized sum of two distinct
basis vectors from the same summand gives $Tq_j=q_j$, by taking
the two limits in that summand. In contrast,
$(Tq_\infty)(0,1)=1/2$ whereas $q_\infty(0,1)=1$.
Thus even the fixed points of $T$ need not be closed in $K$.
The singleton conclusion of Theorem~\ref{singleton} concerns each
minimal family separately.
\end{example}

\section{From a fixed type to a block subspace}\label{blocks}

\begin{proof}[Proof of Theorem~\ref{analytic}]
Choose $q$ as in Theorem~\ref{singleton} and a normalized block
sequence $(v_n)$ representing $q$ by ordinary pointwise convergence
as in Lemma~\ref{rep}. For $a,b\in\osK$ put
$R(a,b)=(|a|^p+|b|^p)^{1/p}$. We claim that
\begin{equation}\label{step}
 \lim_{n\to\infty}q(x+av_n,b)=q(x,R(a,b)).
\end{equation}
If $R=R(a,b)>0$, the limit on the left along any free ultrafilter
equals $M_{a/R,b/R}(q,q)(x,R)$ by using a second copy of the
representing sequence in the inner limit. Apply \eqref{fp}. All
free ultralimits agree, so the ordinary limit exists. For $R=0$
the equality is immediate.

Choose positive $\eta_j$ with $\sum_{j\ge1}\eta_j<\varepsilon/2$.
Suppose $u_1,\ldots,u_{j-1}$ have been selected as a subsequence
of $(v_n)$ and put $E_{j-1}=\operatorname{span}\{u_i:i<j\}$, with
$E_0=\{0\}$. The functions on the left of \eqref{step} have a
common modulus in $(x,a,b)$ by \eqref{mod} and $\norm{v_n}_p=1$.
Convergence is therefore uniform on the compact set
$B_{E_{j-1}}\times\{a\in\osK:|a|\le1\}\times[0,1]$.
Choose the next $u_j$ so that on this set
\begin{equation}\label{recursive}
 |q(x+au_j,b)-q(x,R(a,b))|<\eta_j .
\end{equation}

Given $\sum_{i=1}^m|a_i|^p=1$, set
\[
 x_j=\sum_{i=1}^j a_i u_i,\qquad
 b_j=\left(\sum_{i=j+1}^m|a_i|^p\right)^{1/p}
 \qquad(0\le j\le m).
\]
Disjointness gives $\norm{x_j}_p\le1$, and $b_{j-1}=R(a_j,b_j)$.
Apply \eqref{recursive} with $(x,a,b)=(x_{j-1},a_j,b_j)$ and sum to obtain
\[
 |F(x_m)-q(0,1)|
 \le\sum_{j=1}^m|q(x_j,b_j)-q(x_{j-1},b_{j-1})|
 \le\sum_{j\ge1}\eta_j .
\]
Normalized finite combinations are dense in $S_{[u_j]}$. The same
bound holds there by continuity, giving oscillation at most
$2\sum_j\eta_j<\varepsilon$.
\end{proof}

\section{Stable Banach structures}\label{application}

A Banach space is \emph{stable in the sense of Krivine and Maurey}
if its norm satisfies \eqref{dl} in place of $F$. The norm is bounded
on the sum of any two bounded sets, so the limits exist.
This property passes to subspaces. We recall the precise consequence
of \cite{KM} that we need, including the scalar field issue.

\begin{lemma}\label{embed}
Every infinite-dimensional Krivine--Maurey stable Banach space $Y$
over $\osK$ contains a $\osK$-linear isomorphic copy of $\ell_p(\osN;\osK)$
for some $1\le p<\infty$.
\end{lemma}
\begin{proof}
Pass to a separable infinite-dimensional closed subspace. The real
Krivine--Maurey theorem gives a real-linear embedding
$A:\ell_p(\osN;\osR)\to Y$ bounded below by $c>0$, using the underlying
real space if necessary. This proves the real case.

In the complex case write $z=x+iy$ with $x,y$ real and set
$Sz=Ax+iAy$. This is
bounded and complex-linear. Adding and subtracting $Sz$ and $S\bar z$
gives
\[
 \norm{Sz}+\norm{S\bar z}
 \ge 2c\max\{\norm{x}_p,\norm{y}_p\}\ge c\norm{z}_p.
\]
If $S$ is bounded below on a coordinate tail, we are done. Otherwise,
by density of finitely supported vectors in each tail, choose normalized
successive complex blocks $z_n$ with $\sum_n\norm{Sz_n}<c/2$.
For $z=\sum_n d_nz_n$ we have $\sup_n|d_n|\le\norm{z}_p$, so
$\norm{Sz}\le(c/2)\norm{z}_p$. Now take $w\in[\bar z_n]$ and
apply the displayed inequality to $z=\bar w\in[z_n]$. Since
$\norm{\bar w}_p=\norm{w}_p$, we get $\norm{Sw}\ge(c/2)\norm{w}_p$.
The span $[\bar z_n]$ is an isometric complex copy of $\ell_p$.
\end{proof}

For $c>0$ put $P_c(z)=z/\max\{c,\norm{z}\}$. This map into the
unit ball is $2/c$-Lipschitz by the triangle inequality.

\begin{proposition}\label{transfer}
Let $X$ be Krivine--Maurey stable and let $g:B_X\to[0,1]$ be
uniformly continuous. If $g\circ P_1$ has the double-limit property
for sums on $X$, then $g|_{S_X}$ is oscillation stable.
\end{proposition}
\begin{proof}
Given $Y$ as in the definition, take an embedding $J:E=\ell_p\to Y$
from Lemma~\ref{embed} with $\norm{Jx}\ge c\norm{x}_p$.
Then $F(x)=g(P_c(Jx))$ is uniformly continuous and satisfies
\eqref{dl}, since $P_c(Jx)=P_1(Jx/c)$ and $J/c$ is bounded linear.
Apply Theorem~\ref{analytic} to obtain a closed block span $W$
with $\osc_{S_W}F<\varepsilon$. The space $Z=J(W)$ is closed and
infinite-dimensional. As $x$ ranges over $S_W$, $P_c(Jx)=Jx/\norm{Jx}$
ranges over $S_Z$. Indeed, a preimage of $z\in S_Z$ is
$J^{-1}z/\norm{J^{-1}z}_p$. Thus $\osc_{S_Z}g=\osc_{S_W}F$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
For a stable theory, every formula $\psi(u,v)$, with fixed parameters
allowed, has commuting iterated ultralimits on its sorts. We can
adjoin the parameters to $u$ and repeat them in every row. Suppose the two values on arrays $\psi(u_i,v_j)$ differ. After
interchanging the roles of the variables if necessary let the limit
with $i$ outermost be smaller. Choose $r<s$ strictly between the
values. On a $\osU$-large set of rows the $\osV$-limit is below $r$,
and on a $\osV$-large set of columns the $\osU$-limit is above $s$.
Alternately choose a row from the first set with values above $s$
on the previously chosen columns, then a column from the second set
with values below $r$ on all chosen rows. At each step the finitely
many requirements have large intersection in the relevant ultrafilter.
The selected indices satisfy
\[
 \psi(u_{i_m},v_{j_n})<r<s<\psi(u_{i_n},v_{j_m})\qquad(m<n).
\]
This contradicts stability with gap $s-r$.

Let $(x_i),(y_j)$ be bounded sequences in $X$ and take $L>0$
bounding both in norm. The formula $\psi(u,v)=\norm{u+v}/2$ on
the ball gives
\[
 \norm{x_i+y_j}=2L\,\psi(x_i/L,y_j/L).
\]
Thus $X$ is Krivine--Maurey stable. After affine rescaling if
necessary, take $\varphi$ to be $[0,1]$-valued and put $g=\varphi$.
The ball operation $\sigma_{(L,L)}(u,v)=P_1(Lu+Lv)$ gives
\[
 g(P_1(x_i+y_j))
 =\varphi\bigl(\sigma_{(L,L)}(x_i/L,y_j/L)\bigr).
\]
The right side has commuting iterated ultralimits by stability.
Uniform continuity of formulas and Proposition~\ref{transfer} give
the conclusion.
\end{proof}

\begin{remark}
For complex $X$, the result also holds for any closed infinite-dimensional
real subspace $Y$ with a real subspace $Z$. Apply
Proposition~\ref{transfer} to the underlying real Banach space
with the same function $g$. The two double-limit conditions just
verified are unchanged.

If a convention allows nonclosed $Y$ and $Z$, apply the proof to
$\overline Y$ with error $\varepsilon/2$. The resulting $Z$ has a
basis $(w_j)$ equivalent to the $\ell_p$ basis. Choose $y_j\in Y$
with $\sum_j\norm{y_j-w_j}$ arbitrarily small. The map
$A:w_j\mapsto y_j$ on $Z$ then differs from the inclusion by
arbitrarily small operator norm, since the coefficient functionals
are uniformly bounded. For $\norm{A-I}<1$, $A$ is bounded below and
$\norm{Az/\norm{Az}-z}\le2\norm{A-I}$ on $S_Z$. Uniform continuity
now gives the desired bound on the algebraic span of the $y_j$.
\end{remark}

\begin{corollary}\label{sphere}
Let $X$ be Krivine--Maurey stable and let $f:S_X\to[0,1]$ be
uniformly continuous. Suppose $f$ has a uniformly continuous extension
$G:X\to[0,1]$ with the double-limit property for sums. Then $f$ is
oscillation stable.
\end{corollary}
\begin{proof}
To use Proposition~\ref{transfer} with $g=G|_{B_X}$, consider bounded
sequences $(x_i),(y_j)$. The two iterated limits of
$\max\{1,\norm{x_i+y_j}\}$ agree by norm stability. Denote their
common value by $d$. In either order of limits,
\[
 \norm{P_1(x_i+y_j)-(x_i+y_j)/d}
 \le \frac{|\max\{1,\norm{x_i+y_j}\}-d|}{d}
\]
tends to zero. Uniform continuity permits replacing the input of $G$
by $(x_i+y_j)/d$ in both orders. Now use \eqref{dl} for $G$.
\end{proof}

For instance, one may test \eqref{dl} on the extension $G(0)=0$,
$G(x)=\min\{1,\norm{x}\} f(x/\norm{x})$ for $x\ne0$. This extension
is uniformly continuous: its size is at most $\norm{x}$ near zero,
and normalization is uniformly continuous away from zero.
The double-limit condition is an additional hypothesis.

\begin{corollary}
Let $\norm{\cdot}'$ be an equivalent norm on $X$. If some
infinite-dimensional closed $Y\subseteq X$ and some $\delta>0$
satisfy $\osc_{S_Z}\norm{\cdot}'\ge\delta$ for every infinite-dimensional
closed $Z\subseteq Y$, then the expansion naming the second norm
on $B_X$ has unstable theory.
\end{corollary}
\begin{proof}
Divide the second norm by an upper equivalence constant and apply
Theorem~\ref{main} to the resulting unary predicate.
\end{proof}

\section*{Formalisation and acknowledgements}

The accompanying Lean development proves Theorems~\ref{main}
and~\ref{analytic}. The declarations
\texttt{Hanson.theorem11\_sSup} and \texttt{Hanson.theorem12\_sSup}
state the strict supremum bounds. The proof also establishes
the isomorphic containment in Lemma~\ref{embed}
(\texttt{Hanson.krivineMaurey}). It treats both scalar fields
directly by constructing types invariant under multiplication by
scalars of modulus one. The proof above instead deduces the complex
case from the real theorem.

For Theorem~\ref{analytic} the formal proof uses binary
convolutions and averaging in a minimal invariant family in place of
the harmonic weights of Section~\ref{minimal}. Both proofs use Baire
category to obtain a simultaneous fixed type.

The logical part uses finite tuples of variables, continuous
connectives and the quantifiers $\sup$ and $\inf$. The Lean signature leaves the choice of predicates to the user.
To represent a standard metric structure one supplies the rescaled
distance on each auxiliary sort. Uniform continuity is checked in each
interpretation. The declaration \texttt{Hanson.theorem11\_local}
uses only the absence of the order pattern in the given structure,
so the argument applies in particular to languages with prescribed
continuity moduli.

We used Lean~4.36.0 with mathlib at commit
\texttt{fc4f59e577fe}. The verification concerns the stated theorems
and their Lean proofs. It does not cover every example and corollary.
The \href{https://github.com/BroadbentJim/lean-hanson-oscillation/tree/8693d11d861043d649a03c09c56238daa30e104f}{Lean source and verification scripts}
are available on GitHub at commit \texttt{8693d11d8610}.
The mathematical arguments, manuscript and Lean formalisation
were developed with OpenAI ChatGPT and Codex.

\end{document}